\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=28mm,top=28mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage[hidelinks,pdfauthor={Sultan Zhanakhmetov},pdftitle={Critical Values of Even Bernoulli Polynomials}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\overline{\mathbb F}_2}
\newcommand{\OO}{\mathcal O}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Critical Values of Even Bernoulli Polynomials\par}
\vspace{13pt}
{\large Sultan Zhanakhmetov\par}
\vspace{3pt}
{\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\par}
\vspace{8pt}
24 December 2026
\end{center}
\newcommand{\FF}{\mathbb F}
\newcommand{\tr}[1]{[#1]}
\newcommand{\eps}{\varepsilon}
\newcommand{\val}{v_2}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\begin{abstract}
For $n\ge2$ we prove that two distinct critical points of the even Bernoulli polynomial
$B_{2n}$ have the same value if and only if their sum is one. Equivalently,
in the representation $B_{2n}(X)=P_n((X-1/2)^2)$, the polynomial $P_n$ is
Morse and $P_n(0)$ is a regular value of $P_n$. The proof recovers an
unordered pair of residues from a critical value modulo four. A further
congruence, uniform in $v_2(2n)$, forces every putative extra coincidence
into $\mathbb F_{16}$, where the critical point equation excludes it.
We determine the multiplicities in every complex fibre, prove that the
geometric monodromy groups of $P_n$ and $B_{2n}$ are $S_n$ and
$C_2\wr S_n$, respectively, and describe the smooth plane curve left by
removing the two symmetry lines from $B_{2n}(X)=B_{2n}(Y)$. We also
give applications to power sums, equations in separated variables and
irreducible shifts over finite fields.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11B68. Secondary 11S05, 12D10, 11D41, 14H05.}

\section{Introduction}

We use the convention
\[
 \frac{ze^{Xz}}{e^z-1}=\sum_{j\ge0}B_j(X)\frac{z^j}{j!},
 \qquad B_j=B_j(0),\qquad B_1=-\frac12.
\]
A polynomial of degree $d\ge2$ over a field of characteristic zero is
\emph{Morse} if its derivative has $d-1$ distinct roots in an algebraic
closure and the values at these roots are pairwise distinct.
Write $\Crit(f)$ for the set of roots of $f'$. A regular value is a value
outside $f(\Crit(f))$.

Reflection gives $B_j(1-X)=(-1)^j B_j(X)$. In even degree $m=2n\ge4$,
the points $0$ and $1$ are already distinct critical points with the same
value. More generally, the involution $X\mapsto1-X$ preserves each
critical fibre. We prove that it accounts for every coincidence.

\begin{theorem}\label{main}
Let $n\ge2$. All critical points of $B_{2n}$ are simple. For
$\alpha,\beta\in\Crit(B_{2n})$ one has
\[
 B_{2n}(\alpha)=B_{2n}(\beta)
 \quad\Longleftrightarrow\quad
 \alpha=\beta\ \text{ or }\ \alpha+\beta=1.
\]
In particular there are exactly $n$ distinct critical values.
\end{theorem}

There is a unique monic polynomial $P_n\in\Q[Z]$ of degree $n$ with
\begin{equation}\label{half}
 B_{2n}(X)=P_n\bigl((X-\tfrac12)^2\bigr).
\end{equation}
Indeed, $B_{2n}(Y+1/2)$ is even in $Y$. With this notation the
equivalent assertion is that $P_n$ is Morse and $P_n(0)$ is a regular
value. The regularity clause excludes a coincidence involving the
fixed point of reflection.

\subsection{Relation to earlier work}

Bilu, Brindza, Kirschenhofer, Pint\'er and Tichy
\cite[Theorem 4.1]{B} classified the nontrivial functional
decompositions of Bernoulli polynomials. In particular, the polynomial
in \eqref{half} is indecomposable over $\C$. The distinctness of its
critical values is a stronger requirement. For example, the
indecomposable polynomial $X^5-5X^3+5X$ has four simple critical
points but only two critical values, as follows on substituting
$X=2\cos\theta$.

The simplicity of the zeros of $B_{2n-1}$ is classical
\cite{Br,D}. Since $B'_{2n}=2nB_{2n-1}$, this settles the simplicity
part of Theorem~\ref{main}. We give a local proof because the same
calculation identifies the residue classes needed for the comparison
of values. Pint\'er and Rakaczki \cite{PR} studied roots of odd
multiplicity in shifted Bernoulli polynomials. Rakaczki
\cite[Theorem 2.3]{R} proved that for $n\ge4$ and every $b\in\C$,
$B_{2n}(X)+b$ has at least three simple zeros. See also the survey of
Gy\H{o}ry and Pint\'er \cite{GP}. We obtain the exact minimum $2n-4$
and determine all shifts attaining it.

In the discussion following Theorem 5.8 of \cite{KT}, Kreso and Tichy
consider whether at most two critical points of a Bernoulli or Euler
polynomial can have any given value. Theorem~\ref{main} answers the
even Bernoulli case. Together with the odd-degree result of \cite{Z},
it gives the proposed bound for Bernoulli polynomials of every degree
at least three. The proof of Theorem~\ref{main} is independent of \cite{Z}. The Euler
case is outside the scope of this paper.

\subsection{Outline}

Put $m=2n$. Of the $m-1$ critical points, $1/2$ is the only one
that is not integral at $2$. Each of the others is uniquely determined
by its residue $b$. A comparison modulo four of twice the critical
values recovers the unordered pair $\{b^m,(b+1)^m\}$. The remaining
ambiguity is measured by the reflection invariant $t=b(b+1)$.
We compute the residue of a difference divided by $2m$, keeping the
factor $m$ throughout the error estimates. Two distinct candidate
invariants then satisfy a system of bounded degree over $\FF_2$.
The final contradiction uses only the order of $\FF_{16}^{\times}$.

\section{Local preliminaries}

Let $K$ be the completion of the maximal unramified extension of
$\Q_2$, with valuation ring $\OO$, valuation $\val(2)=1$ and residue
field $\F$. Reduction is denoted by a bar. The notation $\pmod{r}$
in $\OO$ refers to the ideal $r\OO$ for any nonzero integer $r$.
All critical points are algebraic over $\Q$. Fix an embedding of
$\overline{\Q}$ into an algebraic closure of $K$. Equalities between
algebraic numbers can be checked after this embedding. In fact all
the critical points in this proof belong to $K$.

For $b\in\F$, let $[b]\in\OO$ be its Teichm\"uller representative.
Explicitly, $[0]=0$, and for $b\ne0$ of order $d$ we use the unique
$d$-th root of unity reducing to $b$. Existence and uniqueness follow
from Hensel's lemma because $d$ is odd. Lifting in a common finite
residue field gives $[b][c]=[bc]$. Square roots in $\F$ are unique.

\begin{lemma}\label{digits}
For $x,y\in\F$ one has
\begin{equation}\label{add}
 [x]+[y]\equiv[x+y]+2[\sqrt{xy}]\pmod4.
\end{equation}
Consequently $[x]+[y]\bmod4$ determines the unordered pair
$\{x,y\}$, including multiplicities.
\end{lemma}
\begin{proof}
The elements $[\sqrt{x}]+[\sqrt{y}]$ and $[\sqrt{x}+\sqrt{y}]$
agree modulo two, so their squares agree modulo four. Expanding the
first square and using $-2\equiv2\pmod4$ proves \eqref{add}.
Reduction first recovers $x+y$. Subtracting $[x+y]$, dividing by
two and reducing recovers $\sqrt{xy}$ and hence $xy$. The two roots
of $Z^2+(x+y)Z+xy$ give the pair.
\end{proof}

Write $T_j(X)=X^j+(X+1)^j$, including $T_0=2$. The generating function
gives the addition formula and the duplication formula
\[
 B_r(X+Y)=\sum_{j=0}^r\binom rj B_j(X)Y^{r-j},
 \qquad
 2B_r(X)=2^r\bigl(B_r(X/2)+B_r((X+1)/2)\bigr).
\]
For the second identity one adds the generating functions at $X/2$
and $(X+1)/2$ with parameter $2z$ and cancels $1+e^z$.
Expanding both terms gives
\begin{equation}\label{dup}
 2B_r(X)=\sum_{j=0}^{r}2^j\binom rj B_jT_{r-j}(X).
\end{equation}
The odd Bernoulli numbers beyond $B_1$ vanish because
$z/(e^z-1)+z/2$ is even. The von Staudt--Clausen theorem
\cite[Theorem 3]{D} gives $\val(B_j)=-1$ for even $j\ge2$.
In particular $2B_r(X)\in\Z_2[X]$.

\begin{lemma}\label{trunc}
For every integer $r\ge4$ the following coefficientwise congruence holds:
\begin{equation}\label{four}
\begin{aligned}
 2B_r(X)\equiv{}& T_r(X)-rT_{r-1}(X)
 +\frac{r(r-1)}3 T_{r-2}(X)\\
 &-\frac{r(r-1)(r-2)(r-3)}{45}T_{r-4}(X)\pmod{4r}.
\end{aligned}
\end{equation}
For $r\ge3$ the first three terms suffice modulo four.
\end{lemma}
\begin{proof}
The terms displayed come from $B_0=1$, $B_1=-1/2$, $B_2=1/6$
and $B_4=-1/30$. For even $6\le j\le r$,
\[
 \val\left(2^j\binom rj B_j\right)
 =\val(r)+j-1-\val(j)+\val\binom{r-1}{j-1}
 \ge\val(r)+2.
\]
Here we used $\binom rj=(r/j)\binom{r-1}{j-1}$ and
$j-1-\val(j)\ge2$. The product of four consecutive integers is
divisible by eight, so the last displayed term in \eqref{four}
vanishes modulo four. For $r=3$ it is absent.
\end{proof}

\section{Critical points and the first comparison}\label{firstsec}

Fix an even $m=2n\ge4$ for the rest of the proof. Set
\[
 H(X)=2B_{m-1}(X),\qquad G(X)=2B_m(X).
\]
The identity $G'=mH$ follows by differentiating the generating function.

\begin{proposition}\label{classes}
There are $m-2$ integral critical points, with distinct residues given by
the roots of $X(X+1)T_{m-3}(X)$ in $\F$. The remaining point $1/2$
satisfies $\val(G(1/2))=1-m$. All critical points are simple.
\end{proposition}
\begin{proof}
Reducing \eqref{dup} gives
\[
 \overline H=T_{m-1}+T_{m-2}=X(X+1)T_{m-3}
 \quad\text{in }\F[X].
\]
For odd $d=m-3$, the polynomial $T_d$ has degree $d-1$ in characteristic
two, with leading coefficient one. Its roots correspond bijectively to
the $d$-th roots of unity $\eta\ne1$ by $\eta=b/(b+1)$, or
$b=\eta/(1+\eta)$. Since $d$ is odd these roots are distinct, and
neither $0$ nor $1$ is a root of $T_d$. This includes $m=4$, when the
reduced $T_1$ is constant. Hensel's lemma lifts each of the $m-2$
simple roots to a unique root of $H$ in $\OO$.

Reflection gives $H(1/2)=0$. We now have $m-1$ distinct roots of a
polynomial of degree $m-1$. The duplication formula at $X=0$ gives
$B_m(1/2)=(2^{1-m}-1)B_m$, so that $\val(G(1/2))=1-m$.
Every value of $G$ on $\OO$ is integral, separating this point from
all others.
\end{proof}

For an integral critical point $\alpha$ put
\[
 b=\bar\alpha,\qquad c=b+1,\qquad A=[b],\qquad C=[c].
\]
In this notation $C$ need not equal $A+1$.

\begin{lemma}\label{pair}
At an integral critical point one has
\begin{equation}\label{first}
 G(\alpha)\equiv A^m+C^m\pmod4.
\end{equation}
Thus equality of two critical values at integral points with residues
$b,b'$ implies
\begin{equation}\label{pairid}
 \{b^m,c^m\}=\{b'^m,c'^m\},\qquad c'=b'+1.
\end{equation}
\end{lemma}
\begin{proof}
Since $m$ is even, congruent elements modulo two have congruent
$m$-th powers modulo four. Thus $T_m(\alpha)\equiv A^m+C^m\pmod4$.
By Lemma~\ref{trunc} the two correction terms modulo four are
$-mT_{m-1}(\alpha)$ and $m(m-1)T_{m-2}(\alpha)/3$. Their coefficients
are both zero modulo four when $4\mid m$ and both two modulo four
when $m\equiv2\pmod4$. In the latter case their sum vanishes because
$(T_{m-1}+T_{m-2})(b)=0$ in $\F$. This proves \eqref{first}.
Apply Lemma~\ref{digits} to $A^m=[b^m]$ and $C^m=[c^m]$.
\end{proof}

If $bc=0$, the pair in \eqref{pairid} forces $b'c'=0$. The corresponding
lifts are the points $0$ and $1$, since $B_{m-1}=0$ and reflection
interchanges them. We henceforth assume $bc\ne0$. Put
\begin{equation}\label{invars}
 t=bc=b^2+b,\qquad u=b^{m-3}=c^{m-3},\qquad U=[u]=A^{m-3}=C^{m-3}.
\end{equation}
The sum and product of the two entries in \eqref{pairid} are
\begin{equation}\label{sump}
 b^m+c^m=u(1+t),\qquad b^mc^m=u^2t^3,
\end{equation}
since $b+c=1$ and $b^3+c^3=1+t$. Use primes to denote the data of a
second point $\beta$. As $u,u'\ne0$, equality of the sums when $t=1$
forces $t'=1$. Otherwise both sums are nonzero. Dividing the product
by the square of the sum gives
\begin{equation}\label{ratio}
 \frac{t^3}{(1+t)^2}=\frac{t'^3}{(1+t')^2}.
\end{equation}
Our goal is $t=t'$, since $Z^2+Z+t$ has just the two roots $b,c$.
Equation \eqref{ratio} alone does not establish this.

\section{A normalized congruence for the critical value}

Let $\eps$ be the element of $\FF_2$ represented by $m/2-1$.
We use the same symbol for its lift in $\{0,1\}$ when forming
congruences in $\OO$. Write
\[
 \alpha=A+2h,\qquad \alpha+1=C+2k,\qquad
 r=\bar h,\qquad q=\bar k.
\]
Applying \eqref{add} to $b,1$ and then to $b,c$ gives
\begin{equation}\label{lift}
 q=r+\sqrt b,\qquad A+C\equiv1+2[\sqrt t]\pmod4,\qquad
 A^2+C^2\equiv1-2[t]\pmod4.
\end{equation}
Indeed, $2(k-h)=A+1-C$ and $A^2+C^2=(A+C)^2-2AC$.

\begin{lemma}\label{hlemma}
For $bc\ne0$ the critical point equation determines the residue
\begin{equation}\label{h}
 r=t+\sqrt t+\eps+c\sqrt b.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{trunc} applied to $m-1$,
\[
 H(\alpha)\equiv T_{m-1}(\alpha)-(m-1)T_{m-2}(\alpha)
 +\frac{(m-1)(m-2)}3 T_{m-3}(\alpha)\pmod4.
\]
The last term vanishes because $m-2$ is even and
$\overline{T_{m-3}(\alpha)}=u+u=0$. Binomial expansion using
\eqref{invars} gives
\[
 \frac{T_{m-1}(\alpha)}{U}\equiv A^2+C^2+2(Ah+Ck)\pmod4,\qquad
 \frac{T_{m-2}(\alpha)}{U}\equiv A+C\pmod4.
\]
Here $m-1$ is odd and $m-2$ is even. By \eqref{lift},
\[
 0=\frac{H(\alpha)}U
 \equiv 2-m-2[t]+2(Ah+Ck)-2(m-1)[\sqrt t]\pmod4.
\]
Dividing by two and reducing yields
$0=\eps+t+br+cq+\sqrt t$. Now $br+cq=r+c\sqrt b$, which proves
\eqref{h}.
\end{proof}

\begin{proposition}\label{digit}
For every integral critical point with $bc\ne0$ the difference
$G(\alpha)-A^m-C^m$ lies in $2m\OO$, and
\begin{equation}\label{key}
 \overline{\frac{G(\alpha)-A^m-C^m}{2m}}
 =
 u\left(1+t^2+(1+t)\sqrt t+\frac{\eps}{t}\right).
\end{equation}
\end{proposition}

\begin{proof}
We first justify the precision of all divisions. If $a=\val(m)$, the
required modulus before dividing by $2m$ is $2^{a+2}\OO=4m\OO$.
Lemma~\ref{trunc} gives precisely this precision. For $3\le j\le m$,
\[
 \val\left(2^j\binom mj\right)
 =a+j-\val(j)+\val\binom{m-1}{j-1}\ge a+2.
\]
Consequently
\begin{equation}\label{expand}
 (A+2h)^m\equiv A^m+2mA^{m-1}h+
 2m(m-1)A^{m-2}h^2\pmod{4m},
\end{equation}
and the same formula holds with $C,k$. In particular,
$T_m(\alpha)-A^m-C^m\in2m\OO$. All the other terms of \eqref{four}
with $r=m$ belong to $m\OO$. Thus
\[
 L=\frac{G(\alpha)-A^m-C^m}{mU}
\]
is integral. We compute $L$ modulo four before dividing by two.
Let $L_j$ denote the contribution of the term of index $j$ in
\eqref{dup}, with $A^m+C^m$ subtracted in the term of index zero.

By \eqref{expand} and the two expansions in Lemma~\ref{hlemma},
\begin{align*}
 L_0&\equiv2(A^2h+C^2k)+2(m-1)(Ah^2+Ck^2)\pmod4,\\
 L_1&\equiv-A^2-C^2-2(Ah+Ck)\pmod4,\\
 L_2&\equiv\frac{m-1}{3}(A+C)\pmod4.
\end{align*}
For the remaining term,
\[
 L_4=-\frac{(m-1)(m-2)(m-3)}{45}
       \frac{T_{m-4}(\alpha)}{U}.
\]
The coefficient reduces to $2\eps$ modulo four, since $m-2$ is even
and its half has residue $\eps$. Also
\[
 \overline{T_{m-4}(\alpha)/U}=b^{-1}+c^{-1}=1/t.
\]
It follows that $L_4\equiv2\eps[1/t]\pmod4$.

The constant terms of $L_1+L_2$ combine to
\[
 D=-A^2-C^2+\frac{m-1}{3}(A+C)
 \equiv\frac{m-4}{3}+2[t]+2\frac{m-1}{3}[\sqrt t]\pmod4.
\]
In particular $D\in2\OO$ and $\overline{D/2}=m/2+t+\sqrt t$,
where integers in residue-field identities are read modulo two.
All other contributions to $L$ are even. This proves the asserted
divisibility by $2m$ without any restriction on $a$.

The terms involving $h,k$ contribute to $\overline{L/2}$ the quantity
\begin{align*}
 b^2r+c^2q+br^2+cq^2+br+cq
 &=t(r+q)+br^2+cq^2\\
 &=t\sqrt b+r^2+t.
\end{align*}
Here $b^2+b=c^2+c=t$, $q=r+\sqrt b$ and $bc=t$. Summing all terms,
\[
 \overline{L/2}=\frac m2+\sqrt t+r^2+t\sqrt b+\frac{\eps}{t}.
\]
Squaring \eqref{h} gives $r^2=t^2+t+\eps+c^2b$.
Since $m/2+\eps=1$ in $\FF_2$ and $c^2b=ct$, we obtain
\[
 t+c^2b+t\sqrt b=t(b+\sqrt b)=t\sqrt t.
\]
Substitution and multiplication by $\overline U=u$ prove \eqref{key}.
\end{proof}

\begin{corollary}\label{second}
If $G(\alpha)=G(\beta)$ with $t,t'\notin\{0,1\}$, then
\begin{equation}\label{eq2}
 1+t+\sqrt t+\frac{\eps}{t(t+1)}
 =
 1+t'+\sqrt{t'}+\frac{\eps}{t'(t'+1)}.
\end{equation}
\end{corollary}
\begin{proof}
Equation \eqref{pairid} gives the \emph{exact} equality
$A^m+C^m=(A')^m+(C')^m$ in $\OO$ by multiplicativity of the lifts.
Thus the two numerators in \eqref{key} are equal before division.
Compare their normalized residues and divide by the common nonzero
element $u(1+t)=u'(1+t')$ from \eqref{sump}. Finally,
$(1+t^2)/(1+t)=1+t$ in characteristic two.
\end{proof}

\section{Elimination over the field of sixteen elements}

\begin{lemma}\label{small}
Suppose $t,t'\in\F\setminus\{0,1\}$ are distinct and satisfy
\eqref{ratio} and \eqref{eq2} for some $\eps\in\FF_2$. Then $t,t'$
belong to $\FF_{16}$ and both have absolute trace zero. Every root of
$Z^2+Z=t$ or $Z^2+Z=t'$ belongs to $\FF_{16}$.
\end{lemma}
\begin{proof}
Write $s=t+t'$ and $p=tt'$. In particular $s,p\ne0$.
Clearing denominators in \eqref{ratio} gives
\[
 0=t^3+t'^3+t^3t'^2+t'^3t^2=s^3+ps+p^2s.
\]
Dividing by $s$ yields
\begin{equation}\label{sp}
 p^2+p=s^2.
\end{equation}
On the other hand, the sum of the two reciprocal terms without
$\eps$ in \eqref{eq2} is
\[
 \frac{1}{t(t+1)}+\frac{1}{t'(t'+1)}
 =\frac{s^2+s}{p(1+s+p)}.
\]
The denominator is nonzero since $1+s+p=(1+t)(1+t')$.
Thus \eqref{eq2} gives $s+\sqrt{s}+\eps(s^2+s)/(p(1+s+p))=0$.
Squaring and clearing denominators gives
\begin{equation}\label{sq}
 (s^2+s)p^2(1+s+p)^2+\eps(s^2+s)^2=0.
\end{equation}
By \eqref{sp},
\[
 p(1+s+p)=s(s+p),\qquad (s+p)^2=p.
\]
Substituting into \eqref{sq} gives the factorization
\begin{equation}\label{cases}
 (s^2+s)\bigl(s^2p+\eps(s^2+s)\bigr)=0.
\end{equation}

For use in both cases, if $w^4=w+1$ then
$w^{16}=w^4+1=w$, so $w\in\FF_{16}$ and its absolute trace is
\[
 \operatorname{Tr}(w)=w+w^2+w^4+w^8=w+w^2+(w+1)+(w^2+1)=0.
\]

\smallskip\noindent\emph{Case $s=1$.}
We have $p^2+p=1$ and $t^2+t=p$ because $t'=t+1$.
It follows that $t^4+t=1$. The same identity holds for $t'$.
Both elements therefore satisfy the field and trace assertions.

\smallskip\noindent\emph{Case $s\ne1$.}
As $s\ne0$, the first factor in \eqref{cases} is nonzero.
The alternative $\eps=0$ would give $p=0$, which is impossible.
Hence $\eps=1$ and $sp=s+1$. Inserting $p=1+1/s$ in \eqref{sp}
gives $s^4+s+1=0$. Thus $p=s^3$ and $s\in\FF_{16}$ has trace zero.
The two roots of $Z^2+sZ+p$ are
\[
 1+s+s^2,\qquad 1+s^2.
\]
Their sum is $s$ and their product is $1+s+s^3+s^4=s^3$.
These are $t,t'$ in some order. Both have trace zero, since
$\operatorname{Tr}(1)=0$ and $\operatorname{Tr}(s^2)=\operatorname{Tr}(s)=0$.

Finally, if $z^2+z=t$, successive squaring and addition give
$z^{16}+z=t+t^2+t^4+t^8=0$. The same calculation applies to $t'$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Proposition~\ref{classes} the central point is separated and all
critical points are simple. For integral points with equal values the
cases $t=0$ and $t=1$ have already been settled in Section~\ref{firstsec}.
In the remaining cases suppose $t\ne t'$. By \eqref{ratio},
Corollary~\ref{second} and Lemma~\ref{small}, all of
$b,c,b',c'$ belong to $\FF_{16}^{\times}$.

Let $\eta=b/c$. Its order divides both $m-3$ and $15$. It cannot
be one since $b+c=1$. If the order were three, $\eta^4=\eta$ would
give $\eta\in\FF_4$ and $b=\eta/(1+\eta)\in\FF_4\setminus\{0,1\}$.
Then $b^2+b=1$, contrary to $t\ne1$. Thus the order is divisible by
five. In particular $5\mid m-3$, so $\gcd(m,15)\mid3$.

After interchanging $b',c'$ if necessary, \eqref{pairid} gives
$b^m=b'^m$ and $c^m=c'^m$. Each of $b/b'$ and $c/c'$ has order
dividing $\gcd(m,15)$, so
\[
 1+t=b^3+c^3=b'^3+c'^3=1+t'.
\]
This contradiction proves $t=t'$.

Consequently $b'$ is either $b$ or $b+1$, the two roots of
$Z^2+Z+t$. The points $\alpha$ and $1-\alpha$ are roots of $H$
with these respective residues. Uniqueness of the lifts proves that
$\beta$ is one of these two points. The converse follows by reflection.
There is one fixed point and there are $n-1$ two-element orbits among
the $2n-1$ critical points, giving exactly $n$ distinct values.
\end{proof}

\section{The half-degree polynomial and the fibres}

\begin{corollary}\label{morse}
For $n\ge2$, $P_n$ is Morse and $P_n(0)$ is a regular value of $P_n$.
Conversely these two assertions imply Theorem~\ref{main}.
\end{corollary}
\begin{proof}
Differentiate \eqref{half} and write $Y=X-1/2$. Then
\[
 B'_{2n}(Y+1/2)=2Y P_n'(Y^2).
\]
If $P_n'(0)=0$, the root at $Y=0$ has multiplicity at least three.
If a nonzero root of $P_n'$ is multiple, both of its square roots
are multiple roots of the displayed derivative. Theorem~\ref{main}
excludes both possibilities. Two distinct critical points of $P_n$
with the same value would give two distinct reflection pairs with
that value. Similarly $P_n(z)=P_n(0)$ at a critical point $z$ would
give a pair with the central value. Both are excluded.

Conversely, regularity implies $P_n'(0)\ne0$. The derivative then
has a simple zero at the centre and two simple zeros above each
critical point of $P_n$. The Morse condition separates the different
pairs, and regularity separates them from the centre.
\end{proof}

\begin{corollary}\label{shift}
Let $V_n=P_n(\Crit(P_n))$ and $\gamma_n=P_n(0)$. The following table
gives the numbers of distinct roots of each multiplicity of
$B_{2n}(X)-v$ over $\C$. There are no roots of higher multiplicity.
\[
\begin{array}{lccc}
\hline
\text{Value of }v &\text{Simple}&\text{Double}&\text{Number of such values}\\
\hline
v\notin V_n\cup\{\gamma_n\}&2n&0&\text{infinite}\\
v=\gamma_n&2n-2&1&1\\
v\in V_n&2n-4&2&n-1\\
\hline
\end{array}
\]
In particular, for all $v\in\C$,
\[
 \deg\gcd(B_{2n}(X)-v,B'_{2n}(X))\le2.
\]
The minimum number of simple roots is $2n-4$, attained precisely
for $v\in V_n$. One such value is $B_{2n}(0)$.
\end{corollary}
\begin{proof}
The multiple roots are exactly the critical points above $v$. Each is
double because it is a simple zero of the derivative. Theorem~\ref{main}
and Corollary~\ref{morse} give the listed possibilities. The pair $0,1$
lies above $B_{2n}(0)$ since $B_{2n-1}(0)=B_{2n-1}(1)=0$.
\end{proof}

\noindent
In degree four the minimum is zero, as
$B_4(X)-B_4(0)=X^2(X-1)^2$. In degree six it is two, as
\[
 B_6(X)-B_6(0)=X^2(X-1)^2(X^2-X-1/2).
\]
For $n\ge4$, the lower bound of three in \cite[Theorem 2.3]{R}
implies four by reflection, since the centre cannot be a simple root.
Corollary~\ref{shift} improves that bound for $n\ge5$.

\begin{corollary}\label{disc}
Use $\disc(f)=(-1)^{d(d-1)/2}\Res(f,f')$ for a monic polynomial
of degree $d$. Put $\Delta_n(T)=\disc_Z(P_n(Z)-T)$. Then
$\Delta_n$ is squarefree of degree $n-1$, $\Delta_n(\gamma_n)\ne0$,
and
\begin{equation}\label{disceq}
 \disc_X(B_{2n}(X)-T)=(-1)^n4^n(\gamma_n-T)\Delta_n(T)^2.
\end{equation}
\end{corollary}
\begin{proof}
The resultant with $P_n'$ gives
$\Delta_n(T)=(-1)^{n(n-1)/2}n^n
 \prod_{P_n'(z)=0}(P_n(z)-T)$, proving the first assertions.
Let $z_1,\ldots,z_n$ be the roots of $P_n(Z)-T$ over
$\overline{\C(T)}$. Translation preserves root differences.
The roots after centring $B_{2n}(X)-T$ are $\pm\sqrt{z_i}$.
Each pair contributes $4z_i$ to the discriminant. The four differences
between two pairs contribute $(z_i-z_j)^4$ after squaring. Now use
$\prod_i z_i=(-1)^n(\gamma_n-T)$.
\end{proof}

\section{Monodromy and functional decomposition}

We consider geometric monodromy over $\C(T)$, so that $T$ is
transcendental. These groups do not prescribe the Galois group of a
particular specialization such as $T=0$.

\begin{corollary}\label{mono}
In their natural permutation actions on the roots,
\[
 \Gal(P_n(Z)-T\,/\,\C(T))=S_n,\qquad
 \Gal(B_{2n}(X)-T\,/\,\C(T))=C_2\wr S_n.
\]
The same equalities hold with $\Q(T)$ in place of $\C(T)$.
\end{corollary}
\begin{proof}
We use the standard identification of the monodromy of a complex
polynomial covering with the Galois group of its splitting field over
$\C(T)$, as in the monodromy framework of \cite[Section 3]{KT}.
Delete the finite critical values of $P_n$ from the target affine line
and their full inverse images from the source. The source remains
connected, being a plane minus finitely many points. Thus the action
on the $n$ sheets is transitive. The fundamental group of the base
is generated by based loops around the deleted values. Each acts as
a transposition, since precisely one point over the value has local
degree two and all others have local degree one. Make the sheets the
vertices of a graph and the generating transpositions its edges.
Transitivity makes the graph connected. Transpositions along a path
generate the transposition of its endpoints by conjugation, so these
generators give $S_n$.

For the second assertion use the centred coordinate $Y=X-1/2$.
The map $Y\mapsto P_n(Y^2)$ has $n$ pairs of sheets
$\{\sqrt{z_i},-\sqrt{z_i}\}$ over a generic value, with $P_n(z_i)=T$.
Consequently its group $G$ preserves these pairs and is contained
in $(C_2)^n\rtimes S_n$. The splitting field contains all the $z_i$,
so restriction maps $G$ onto $S_n$ on the pairs. Equivalently,
deleting the extra value $\gamma_n$ from the base leaves the
monodromy of $P_n$ unchanged, since it is a regular value of $P_n$.

The fibre above $\gamma_n$ has just one double point, at $Y=0$.
A loop about $\gamma_n$ therefore interchanges the two members of a
single pair and fixes all other sheets. Conjugation by elements
mapping onto $S_n$ supplies such a flip on every pair. The flips
commute and generate $(C_2)^n$. This proves equality with the full
wreath product. Over $\Q(T)$ the arithmetic groups contain their
geometric subgroups. The same upper bounds apply because the
partition into pairs is defined over $\Q(T)$. Hence the groups
cannot increase.
\end{proof}

\begin{corollary}\label{decomp}
The polynomial $P_n$ is indecomposable over $\C$. Every nontrivial
polynomial decomposition of $B_{2n}$ over $\C$ is equivalent to
\eqref{half} up to an invertible linear change of the intermediate
variable.
\end{corollary}
\begin{proof}
For $f=g\circ h$ with both degrees greater than one, the roots of
$f(X)-T$ are partitioned by their $h$-values into blocks of size
$\deg h$. The monodromy preserves this partition. In the natural
action of $S_n$, a block containing two letters must contain every
letter, by permutations fixing the first. This proves the claim for
$P_n$.

For the wreath product, a block containing letters from two
different pairs contains both pairs. Indeed a flip in one pair fixes
the chosen letter in the other, so the image of the block intersects
the original and must equal it. The permutations fixing the first
pair can send the second to any other pair, so the block is the whole
set. Hence a nontrivial proper block is precisely a pair. In a
nontrivial decomposition of $B_{2n}$, $h$ is therefore quadratic and
takes equal values at $X$ and $1-X$ on the generic fibre.
A root of $B_{2n}(X)-T$ is transcendental over $\C$, so
$h(X)=h(1-X)$ identically. Thus $h(X)=a(X-1/2)^2+b$ with $a\ne0$.
This recovers the even-degree case of \cite[Theorem 4.1]{B}.
\end{proof}

\section{Equality curves and rational points}

\begin{theorem}\label{curves}
Set
\[
 R_n(U,V)=\frac{P_n(U)-P_n(V)}{U-V},\qquad
 W_n(X,Y)=R_n\bigl((X-1/2)^2,(Y-1/2)^2\bigr).
\]
The projective plane closures of $R_n=0$ and $W_n=0$ are smooth and
geometrically irreducible. Their respective genera are
\[
 g_R=\frac{(n-2)(n-3)}2,\qquad
 g_W=(2n-3)(n-2).
\]
In particular the factorization over $\C$ is
\begin{equation}\label{fac}
 B_{2n}(X)-B_{2n}(Y)=(X-Y)(X+Y-1)W_n(X,Y),
\end{equation}
with three distinct irreducible factors.
\end{theorem}
\begin{proof}
The identity follows from the difference of two squares. We check
smoothness over $\C$. Off the diagonal at a zero of $R_n$, the
partial derivatives are $P_n'(U)/(U-V)$ and $-P_n'(V)/(U-V)$.
Their simultaneous vanishing would contradict the Morse property.
On the diagonal $R_n(z,z)=P_n'(z)$. At a zero there, both partial
derivatives are $P_n''(z)/2\ne0$, by Taylor expansion.

For $W_n$ write $x=X-1/2$, $y=Y-1/2$. At points with $xy\ne0$
the change $(x,y)\mapsto(x^2,y^2)$ has invertible differential,
so smoothness follows from that of $R_n=0$. The point $x=y=0$ is
absent since $R_n(0,0)=P_n'(0)\ne0$. If $x=0$, $y\ne0$ and
$R_n(0,y^2)=0$, then $P_n(y^2)=P_n(0)$. Regularity gives
$P_n'(y^2)\ne0$, so $2y\,\partial_V R_n(0,y^2)\ne0$.
The case $y=0$ follows by symmetry.

At infinity the leading homogeneous forms are
\[
 \frac{U^n-V^n}{U-V},\qquad
 \frac{X^{2n}-Y^{2n}}{X^2-Y^2}.
\]
The first is a product of the distinct lines $U-\zeta V$ with
$\zeta^n=1$, $\zeta\ne1$. In the second the slopes are the $2n$-th
roots of unity other than $1$ and $-1$. The corresponding points on
the line at infinity are simple, so the projective curves are smooth
there as well.

A repeated component would be singular along that component, and
two distinct positive-degree plane components meet by B\'ezout's
theorem, producing a singularity. Smoothness therefore implies
geometric irreducibility. The smooth plane genus formula
$(d-1)(d-2)/2$ applied to degrees $n-1$ and $2n-2$ gives the result
\cite[Chapters I and IV]{H}.
The two linear factors in \eqref{fac} are distinct and $W_n$ has
degree at least two.
\end{proof}

\begin{corollary}\label{rat}
For any fixed number field $L$ and $n\ge3$, the set
\[
 \{(x,y)\in L^2:B_{2n}(x)=B_{2n}(y),\ x\ne y,\ x+y\ne1\}
\]
is finite. For $n\ge5$ the set of $(u,v)\in L^2$ with
$P_n(u)=P_n(v)$ and $u\ne v$ is finite. No bound on denominators
is imposed in either assertion.
\end{corollary}
\begin{proof}
All the indicated pairs lie on the corresponding residual curve in
Theorem~\ref{curves}. Its smooth projective model has genus greater
than one in the stated range. Apply Faltings' theorem \cite{F}.
For $W_2$ the genus is zero, while $W_3$ has genus three.
For $R_n$ the first genus greater than one occurs at $n=5$.
\end{proof}

\begin{corollary}\label{complex}
If $f,g$ are nonconstant meromorphic functions on $\C$, then
\[
 \begin{array}{ll}
 P_n(f)=P_n(g)\ \Longrightarrow\ f=g & (n\ge5),\\
 B_{2n}(f)=B_{2n}(g)\ \Longrightarrow\
 f=g\ \text{or}\ f+g=1 & (n\ge3).
 \end{array}
\]
\end{corollary}
\begin{proof}
Meromorphic functions form a field. In the first case factor out $f-g$,
and in the second use \eqref{fac}. If no linear factor vanishes
identically, then $R_n(f,g)=0$ or $W_n(f,g)=0$, respectively.
In each case the pair gives a nonconstant
holomorphic map from $\C$ to the corresponding projective curve in
Theorem~\ref{curves}. At a pole one obtains the extension by multiplying
the three homogeneous coordinates by a local parameter to the largest
pole order. A compact Riemann surface of genus greater than one has
the unit disk as universal cover. Such a map lifts to the disk because
$\C$ is simply connected and is constant by Liouville's theorem.
For the first assertion one may alternatively apply Fujimoto
\cite[Theorem 1.2]{Fu}. Indeed $P_n$ is monic, has only simple zeros
by \eqref{half} and \cite[Theorem 2]{D}, and has $n-1\ge4$ distinct
critical points with distinct values by Corollary~\ref{morse}.
The second assertion uses the residual curve $W_n=0$ directly.
\end{proof}

\section{Power sums and further applications}

\subsection{The full polynomial in the triangular variable}

Let $S_{2n-1}(N)=\sum_{j=1}^N j^{2n-1}$ for integers $N\ge0$ and
extend this sum polynomially. We specify the normalization because
a power of the triangular variable is sometimes factored out in the
definition of a Faulhaber polynomial, as discussed in \cite{Ke}.
With $Y=N(N+1)/2$ put
\[
 Q_n(Y)=\frac{P_n(2Y+1/4)-P_n(1/4)}{2n}.
\]
The identity $B_m(X+1)-B_m(X)=mX^{m-1}$ follows from the generating
function. Telescoping from $1$ to $N$ and using
$B_{2n}(1)=B_{2n}(0)$ gives
\[
 S_{2n-1}(N)
 =\frac{B_{2n}(N+1)-B_{2n}(0)}{2n}
 =Q_n\bigl(N(N+1)/2\bigr).
\]
Here $(N+1/2)^2=2Y+1/4$. This is a polynomial identity because it
holds for infinitely many integers.

\begin{corollary}\label{faul}
The full polynomial $Q_n$ is Morse for every $n\ge2$. Its zero at
$Y=0$ is double and its remaining $n-2$ zeros are simple.
Its geometric monodromy is $S_n$. For $n\ge3$ and a fixed number
field $L$ there are only finitely many pairs $(x,y)\in L^2$ with
$S_{2n-1}(x)=S_{2n-1}(y)$, $x\ne y$ and $x+y\ne-1$.
\end{corollary}
\begin{proof}
Invertible affine changes of source and target preserve local degrees,
equality of values and the permutation action on a generic fibre.
The conclusions for $Q_n$ follow from Corollaries~\ref{morse}
and~\ref{mono}, since $1/4$ is a critical point of $P_n$ arising
from the pair $0,1$. The last assertion is Corollary~\ref{rat}
applied to $x+1,y+1$.
\end{proof}

\subsection{A uniform statement for Bernoulli polynomials}

\begin{corollary}\label{both}
For $j\ge3$ and $v\in\C$, a multiple root of $B_j(X)-v$ is double.
The minimum number of simple roots as $v$ varies is
\[
 \begin{cases}
 j-2 & \text{if $j$ is odd},\\
 j-4 & \text{if $j$ is even}.
 \end{cases}
\]
In particular, every critical value occurs at no more than two
critical points. Two distinct critical points give the same value
exactly when $j$ is even and their sum is one.
\end{corollary}
\begin{proof}
The even case follows from Theorem~\ref{main} and Corollary~\ref{shift}. For odd $j$, the Morse
property proved in \cite[Theorem 1]{Z} gives a unique double root
above each critical value and no multiple root elsewhere. A critical
value exists because $B_j'$ is nonconstant.
\end{proof}

\subsection{Equations in separated variables}

\begin{corollary}\label{dioph}
Let $L$ be a number field, $S$ a finite set of places including the
Archimedean places and $\mathcal O_S$ its ring of $S$-integers.
Let $n\ge3$ and let $f=P_n$ or $Q_n$. Suppose $g\in L[X]$ has
degree at least three, has at least two distinct critical points
over $\overline L$ and takes distinct values at distinct critical
points. The following conditions are equivalent.
\begin{enumerate}
\item For some $0\ne d\in\mathcal O_S$ there are infinitely many
$(x,y)\in L^2$ with $f(x)=g(y)$ and $dx,dy\in\mathcal O_S$.
\item $f(X)=g(aX+b)$ for some $a\in L^\times$ and $b\in L$.
\end{enumerate}
In particular, if $n,r\ge3$ are unequal, then for each fixed such
$d$ the equation
\[
 B_{2n}(x)=B_{2r}(y)
\]
has only finitely many solutions with $dx,dy\in\mathcal O_S$.
The same holds for $S_{2n-1}(x)=S_{2r-1}(y)$.
\end{corollary}
\begin{proof}
By Corollaries~\ref{morse} and~\ref{faul}, $f$ has $n-1\ge2$
simple critical points with distinct values. These statements hold
over every algebraic closure of a number field containing the
coefficients, since they concern algebraic equalities. The equivalence
now follows from Kreso and Tichy \cite[Theorem 1.1]{KT}. For the
reverse implication one may also take $x\in\mathcal O_S$ and
$y=ax+b$, clearing the denominators of $a,b$ once.

For the Bernoulli equation apply the equivalence to $P_n,P_r$.
The degree difference excludes the affine identity. The two arguments
$(x-1/2)^2$ and $(y-1/2)^2$ have a common denominator dividing
$4d^2$ in $\mathcal O_S$, since $4d^2(x-1/2)^2=(2dx-d)^2$
and likewise for $y$. Each argument has at most two preimages.
For the power sums use $Q_n,Q_r$ and the arguments $x(x+1)/2$ and
$y(y+1)/2$, with $d^2x(x+1)=(dx)(dx+d)\in\mathcal O_S$ and
likewise for $y$. Hence $2d^2$ clears both denominators. This gives finiteness
in each case.
\end{proof}

\subsection{Simultaneous irreducible shifts over prime fields}

\begin{corollary}\label{finite}
Fix $n\ge2$, $k\ge1$ and $f=P_n$ or $Q_n$. For every sufficiently
large prime $p$ and pairwise distinct $h_1,\ldots,h_k\in\FF_p$,
\[
 \#\{a\in\FF_p:\bar f(X)+a+h_i\text{ is irreducible in }\FF_p[X]
       \text{ for every }i\}
 =\frac{p}{n^k}+O_{n,k}(\sqrt p).
\]
Here the bar denotes reduction at $p$. For $k=1$ the main term is
$p/n$, and for $k=2$ with shifts zero and one it is $p/n^2$.
\end{corollary}
\begin{proof}
Divide $f$ by its leading coefficient $\lambda$ to obtain a monic
Morse polynomial $f_0$. The discriminant of $f_0'$ and the
discriminant in $T$ of $\disc_X(f_0(X)-T)$ are nonzero rational
numbers, using the convention that the discriminant of a linear
polynomial is one. This follows from simplicity and the resultant
formula in the proof of Corollary~\ref{disc}. Exclude primes at most
$n$, primes dividing coefficient denominators, and primes at which
$\lambda$, either discriminant or the relevant leading coefficients
are not units. Outside this finite set, reduction preserves the
degrees and the Morse property. Kurlberg and Rosenzweig
\cite[Theorem 1, equation (2)]{KR} give the stated estimate for
$\bar f_0$ with any distinct shifts, in particular $h_i/\bar\lambda$.
No disjointness of translated critical-value sets is required. As $a$ varies,
$a/\bar\lambda$ runs through $\FF_p$, and multiplying by a nonzero
scalar does not change irreducibility.
\end{proof}

\section{Checks independent of the proof}

We describe two exact tests to make the computations reproducible.
Neither test enters the proof of Theorem~\ref{main}.

\paragraph{Discriminants over the rationals.}
For each of the 49 integers $2\le n\le50$ we expanded
$B_{2n}(X+1/2)$, retained the coefficients of $X^{2j}$ as the
coefficients of $Z^j$ in $P_n$, and checked \eqref{half} by substitution.
We evaluated $\disc_Z(P_n(Z)-i)$ for $0\le i<n$ and recovered
$\Delta_n$ by Newton interpolation. Explicitly, if $v_i$ denotes
this list and $\nabla v_i=v_{i+1}-v_i$, we used
\[
 \Delta_n(T)=\sum_{j=0}^{n-1}(\nabla^j v_0)\binom{T}{j}.
\]
The degree is at most $n-1$ by the resultant with $P_n'$.
In every case we verified the value at the additional point $T=n$,
degree $n-1$, $\gcd(\Delta_n,\Delta_n')=1$, and
$\Delta_n(P_n(0))\ne0$ in exact rational arithmetic.

\paragraph{A power-sum check at high dyadic precision.}
An alternative evaluation of $2B_j(X)$ for $j\ge1$ is
\begin{equation}\label{test}
 \frac18\sum_{i=0}^{15}(X+i)^j\equiv2B_j(X)\pmod{4j}.
\end{equation}
Indeed, telescope the difference formula for $B_{j+1}$ and expand
$B_{j+1}(X+16)$ at $X$. After division by $8(j+1)$, the leading
term is $2B_j(X)$. For $1\le l\le j$ the other terms are
\[
 \frac{16^l}{l+1}\binom jl\,2B_{j-l}(X).
\]
Their coefficients have valuation at least
$\val(j)+4l-\val(l)-\val(l+1)\ge\val(j)+2$, proving \eqref{test}.

For each degree $d=2,3,4,5,6,8$ we used a monic lift with coefficients
zero or one of an irreducible polynomial over $\FF_2$. In the indicated
order the binary coefficient masks were $7,11,19,37,67,283$, with
bit $i$ denoting the coefficient of $X^i$. We worked modulo $2^{62}$
in these quotient rings. Teichm\"uller lifts were computed by raising
an arbitrary lift to $2^{d\lceil62/d\rceil}$. For a unit, its quotient
by the Teichm\"uller lift is $1$ modulo two, so repeated squaring
gives the required precision while the indicated power fixes the lift.

For each $b\in\FF_{2^d}\setminus\{0,1\}$ let $o$ be the order of
$b/(b+1)$. For each
\[
 a\in\{1,2,3,4,7,12,20,32,48,56\}
\]
choose the least positive odd $\ell$ with $2^a\ell\equiv3\pmod o$
and set $m=2^a\ell$. This ensures $b^{m-3}=c^{m-3}$.
We computed $r$ independently as $\overline{H(A)/2}/u$ using
\eqref{test}. Indeed $H'(A)$ has residue $u$ by
$H'=2(m-1)B_{m-2}$ and \eqref{dup}. Taylor expansion modulo four
therefore gives this expression for the lift digit.

We checked \eqref{h}, took $x=A+2\hat r+4\hat c$ with coefficient
lifts of $r,c$, and checked $H(x)\equiv0\pmod4$. This gives the same
residue in \eqref{key} as the exact root, since the calculation there
depends only on $x\bmod4$. We evaluated $G(x)$ by \eqref{test}
and checked \eqref{first}, divisibility by $2m$ and \eqref{key}.
The division by eight leaves 59 bits, while $a+2\le58$ bits suffice.
The odd part of $m$ reduces to one after removing the power of two.
All $10\sum_{d\in\{2,3,4,5,6,8\}}(2^d-2)=3680$ tests passed.

\paragraph{Use of artificial intelligence and computational tools.}
The author directed the research.
OpenAI's ChatGPT was used extensively in developing and checking the
proof, searching the literature and preparing the manuscript.
Computations used Python with \texttt{python-flint} 0.9.0.

\end{document}